\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,top=1in,bottom=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Parity-complete planar multipoles at every multiplicity},
  pdfauthor={KeSuu},pdflang={en-GB}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\xor}{\mathbin{\triangle}}
\newcommand{\U}{\mathcal U}
\newcommand{\B}{\mathcal B}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\site}[3]{\put(#1,#2){\circle*{3.5}}\put(#1,#2){#3}}
\title{\vspace{-1.7em}Parity-complete planar multipoles\\at every multiplicity}
\author{KeSuu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Assign a set of $q$ colours from a palette of $rq$ to each edge of an
$r$-regular graph with dangling edges, so that the sets at each vertex
partition the palette. On the dangling edges each colour must occur
with the parity of the number of vertices. For every $r\ge 3$ and
every admissible boundary size $t$ and order parity, we construct one
connected plane multipole on which this condition suffices simultaneously
for all $q\ge 1$. Its $t$ dangling edges have distinct roots on one face
in any prescribed order. The construction uses $O(r^4(t+1))$ vertices
and has pathwidth $O(r)$. A simple plane realisation exists precisely
for $3\le r\le 5$. We also give a finite test for this extension property
on a given multipole and characterise the multipoles that admit a
completion to an $r$-graph by their odd cuts.
\end{abstract}

\section{The boundary problem}

Cutting a graph along a vertex set leaves two pieces with corresponding
dangling edges. To glue two edge-colourings one needs to know which
colours occur at each cut edge. Counting their occurrences gives a
necessary parity condition. How much of a graph is needed to realise
\emph{every} boundary assignment allowed by parity, even if one chooses
the multiplicity of the colouring only after constructing the graph?

An \emph{$r$-regular multipole} is a finite loopless multigraph with
$t$ numbered dangling edges, called \emph{ports}. Each port contributes
one to the degree of its incident vertex, its \emph{root}. All degrees
are $r$. Parallel edges are distinct objects. Order, connectivity and
pathwidth refer to the graph on the vertices, with ports omitted.
A plane multipole with cofacial ports is drawn in a disc with the free
ends on the boundary. The cyclic order refers to these ends.

Fix a positive integer $q$ and a palette $\Omega$ of $rq$ distinct names.
In a \emph{$q$-fold colouring}, each edge and each port receives a
$q$-subset of $\Omega$, and at every vertex the incident sets partition
$\Omega$. Equivalently, each name specifies one matching covering every
vertex, where a port covers its root. These $rq$ named matching rows
collectively use each individual edge and port exactly $q$ times. Rows
may coincide as matchings. This is a proper edge-colouring of the graph
obtained by making $q$ copies of every edge and port, with the order of
the copies forgotten.

Write $\epsilon=|V|\bmod 2$. A boundary word $B=(B_1,\ldots,B_t)$ is
\emph{admissible} if each $B_i$ has size $q$ and
\begin{equation}\label{eq:parity}
  |\{i:x\in B_i\}|\equiv\epsilon\pmod 2
       \qquad(x\in\Omega).
\end{equation}
Indeed, a matching row counts each internal edge twice when it covers
vertices. The possible parameters for a nonempty collection of words are
\begin{equation}\label{eq:admissible}
  \epsilon=0,\quad t\ \text{even},
  \qquad\text{or}\qquad
  \epsilon=1,\quad t\ge r,\quad t\equiv r\pmod 2.
\end{equation}
Here $t\equiv r\epsilon\pmod 2$ follows from the degree sum, and in the
odd case every name must appear. Conversely, use identical sets in
pairs, reserving $r$ ports for a partition of $\Omega$ in the odd case.
We call a multipole \emph{parity-complete} at $q$ if every admissible
word extends to a $q$-fold colouring.

\begin{theorem}\label{thm:main}
Let $r\ge3$ and let $t\ge0$ and $\epsilon\in\{0,1\}$ satisfy
\eqref{eq:admissible}. For any prescribed cyclic order of the $t$ ports
there is a connected plane $r$-regular multipole $\U$ of order parity
$\epsilon$ with distinct port roots on one face in that order.
The same $\U$ is parity-complete at every $q\ge1$. It has order
$O(r^4(t+1))$ and pathwidth $O(r)$.

For $r=3,4,5$ one may also require simplicity with the same bounds.
For $r\ge6$ even the degree and embedding requirements preclude
simplicity. Without planarity one may require simplicity for every
$r\ge3$, with order $O_r(t+1)$ and pathwidth $O(r)$.
\end{theorem}

The order is optimal up to a factor depending on $r$, since the roots
alone require $t$ vertices. The degree restriction is necessary for
arbitrary widths. A connected multipole of degree two with $n$ vertices
and $m$ internal edges has $2n=2m+t$ and $m\ge n-1$, so $t\le2$.

\paragraph{Related work.}
For $r=3$ and $q=1$ the problem is that of colour-complete cubic
multipoles. Fiol and Vilaltella \cite[Propositions 3.2 and 3.3]{FV}
give a composition and linear order bounds. For $r=3$ and $q=2$ the
six rows are those of a Berge--Fulkerson colouring.
M\'a\v{c}ajov\'a and Mazzuoccolo \cite[Proposition 2.3]{MM}
classify the four-port words by splitting them into two triples of
colours. Davis \cite{Davis} gives an eight-vertex four-port switch
and a fixed network for arbitrary boundary size in this doubled cubic
case. We follow Davis's idea of routing pairs of labels through a fixed
network. We use a different, cofacial switch and give a schedule of
operations whose length is independent of $q$.
For planar boundary colourings and noncrossing Kempe chains, see
Dvo\v{r}\'ak and Lidick\'y \cite[Sections 1.1 and 1.2]{DL}.

Two observations give the size bounds. First, we can correct an entire
set of colours at a time on a pair of tracks. Second, the symmetric
difference of an arbitrarily long prefix of a word can be carried by
$r$ or $r+1$ tracks. We therefore need the correction procedure only
on blocks with at most $2r+2$ ports. Section~\ref{sec:test} treats the
separate question of testing an arbitrary multipole. Section~\ref{sec:cuts}
uses the construction to complete a prescribed piece while keeping its
edges and matching rows.

\section{A plane switch for two sets}\label{sec:switch}

Write $A\xor B$ for symmetric difference. Read the four ports of a
rectangle clockwise from the upper left. Thus the inputs are at
positions $0,1$ and the outputs, from left to right, at $3,2$.

\begin{lemma}\label{lem:switch}
For every $r\ge3$ there is a connected plane switch on ten vertices
with four distinct port roots in this order. For all $q\ge1$ it can
send $A,B$ to $C,D$ if and only if
\begin{equation}\label{eq:move}
                  A\xor B=C\xor D,
\end{equation}
where each set is a $q$-subset of the same $rq$ names.
\end{lemma}

\begin{proof}
We first work with three colours and $q=1$. Stack the square $S$ above
the six-vertex graph $L$ of Figure~\ref{fig:switch}. In each block
use the local port numbers $0,1,2,3$. Join vertex $3$ of $S$ to $0$
of $L$, and $2$ of $S$ to $1$ of $L$. The internal edge orders for the
two blocks are
\[
   S:\ 01,12,23,30,\qquad
   L:\ 03,04,12,14,25,35,45 .
\]

\begin{figure}[ht]
\centering
\begin{minipage}[c]{.39\linewidth}
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(136,134)(-8,-4)
\small\linethickness{.7pt}
\put(20,124){\line(0,-1){112}}
\put(92,124){\line(0,-1){112}}
\put(20,110){\line(1,0){72}}
\put(20,78){\line(1,0){72}}
\put(20,56){\line(1,0){72}}
\put(20,26){\line(1,0){72}}
\put(56,56){\line(0,-1){30}}
\site{20}{110}{\put(-12,-3){$0$}}
\site{92}{110}{\put(6,-3){$1$}}
\site{92}{78}{\put(6,-3){$2$}}
\site{20}{78}{\put(-12,-3){$3$}}
\site{20}{56}{\put(-12,-3){$0$}}
\site{92}{56}{\put(6,-3){$1$}}
\site{92}{26}{\put(6,-3){$2$}}
\site{20}{26}{\put(-12,-3){$3$}}
\site{56}{56}{\put(-3,4){$4$}}
\site{56}{26}{\put(-3,-12){$5$}}
\put(113,91){$S$}
\put(113,38){$L$}
\end{picture}
\end{minipage}
\begin{minipage}[c]{.55\linewidth}
\centering
\begin{tabular}{ccc}
\toprule
Block & Port word & Edge colours\\
\midrule
$S$ & \texttt{0000} & \texttt{1212}\\
    & \texttt{0011} & \texttt{1202}\\
    & \texttt{0110} & \texttt{2021}\\
\addlinespace
$L$ & \texttt{0000} & \texttt{1221120}\\
    & \texttt{0101} & \texttt{2120102}\\
    & \texttt{0110} & \texttt{1220021}\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{The switch and its onefold colourings. Numbers in the drawing
are local vertex indices. Each vertical edge between the blocks
joins ports of equal colour.}\label{fig:switch}
\end{figure}

Each line of the table gives three distinct colours at each vertex.
For equal inputs, $S$ changes their common colour to any prescribed
common output colour and $L$ passes it on. For distinct inputs, $S$
passes them on and $L$ can put them in either order. Up to renaming,
these are all even words of length four.

Use the colouring with word \texttt{0000} on both blocks. The edges
coloured $1$ form an internal perfect matching. Add $r-3$ parallel
copies of this matching, using one new colour per copy. The copies
fit alongside the old edges. The resulting graph works for every
onefold even word on $r$ colours, since such a word uses at most two
colours and the palette can be permuted.

Now let $q$ be arbitrary. Condition~\eqref{eq:move} means precisely
that every name occurs evenly. Give each of the $f$ names occurring
four times a group of its own. Regard a name occurring twice as an
edge between its two port positions. The resulting four-vertex
multigraph is $(q-f)$-regular. Adding the degree equations at two
vertices and subtracting those at the other two shows that opposite
edges have equal multiplicities. Pair opposite edges one for one.
This gives $q-f$ more groups, each containing two names.

Each of the $q$ groups now supplies one name at each port. Distribute
the unused names among the groups to bring every group to size $r$.
Colour the same switch once for each group and take the union of the
sets on each physical edge. The palettes are disjoint, so all edge
sets have size $q$ and the vertex partitions hold. Necessity follows
from \eqref{eq:parity}.
\end{proof}

\section{A fixed sequence of pair operations}\label{sec:blocks}

Suppose that $b$ is even and that the $q$-sets $W_1,\ldots,W_b$
have empty symmetric difference. Call the positions \emph{tracks}, to
distinguish them from matching rows. An operation on two tracks replaces
their sets by any two $q$-sets with the same symmetric difference.
In particular one may exchange the two sets or leave them unchanged.

\begin{lemma}\label{lem:schedule}
For every even $b\ge2$ there is a list of $O(b^3)$ pairs of tracks
depending only on $b$ with the following property. Given any such
$W_1,\ldots,W_b$ and any target $q$-set $A\subseteq\Omega$, operations
on these pairs in the listed order can make every track equal to $A$.
\end{lemma}

\begin{proof}
Fix tracks in the order $i=1,\ldots,b-1$, leaving each fixed track
untouched thereafter. During stage $i$ write
\[
  X=W_i\setminus A,\qquad Y=A\setminus W_i,\qquad
  J=\{i+1,\ldots,b\}.
\]
The two sets have the same size. Every $x\in X$ is present on at least
one track in $J$, since it occurs evenly and does not occur before $i$.
Every $y\in Y$ is absent on at least one track in $J$, since it is
absent evenly and is present before $i$. We update $X,Y$ whenever
$W_i$ changes.

\paragraph{First pass.}
Visit each $j\in J$ in increasing order. Choose equally large subsets
of $X\cap W_j$ and $Y\setminus W_j$, taking all of the smaller set.
In both $W_i$ and $W_j$ replace the chosen elements of the first subset
by those of the second. This operation toggles the same names on both
tracks and shrinks $X,Y$ by the same amount. Afterwards
\begin{equation}\label{eq:separation}
  \text{for each }j\in J,\qquad
  X\cap W_j=\varnothing\quad\text{or}\quad Y\subseteq W_j .
\end{equation}
Indeed, the alternative holds for $j$ as soon as we visit it and
subsequent steps of this pass only shrink $X,Y$.

\paragraph{Second pass.}
Visit all ordered pairs $(j,k)$ of distinct elements of $J$ in
lexicographic order. Put
\[
   n=\min\{|X\cap W_j|,\ |Y\setminus W_k|\}.
\]
If $n=0$, perform two identities. Otherwise choose $n$-sets
$P\subseteq X\cap W_j$ and $Q\subseteq Y\setminus W_k$.
By \eqref{eq:separation}, $W_j$ contains $Y$ and $W_k$ misses all
of $X$. Hence $P\cup Q\subseteq W_j\setminus W_k$. In particular
$W_k\setminus W_j$ has at least $n$ elements because the track sizes
are equal. Choose an $n$-set $Z$ there. It is disjoint from $X\cup Y$.

First exchange $P$ on track $j$ with $Z$ on track $k$. Then replace
$P$ by $Q$ on both $i$ and $k$. Both operations preserve the symmetric
difference on their two tracks. The net effect on the three tracks is
\[
 \begin{array}{c|ccc}
          & i & j & k\\ \hline
   \text{remove} & P & P & Z\\
   \text{insert} & Q & Z & Q
 \end{array}
\]
Thus $X$ loses $P$ and $Y$ loses $Q$. For every later track $\ell$,
both $X\cap W_\ell$ and $Y\setminus W_\ell$ can only shrink, since
$Z$ lies outside $X\cup Y$. This proves that
\eqref{eq:separation} persists and that a processed pair can never
again have both sets in the minimum nonempty.

If $X,Y$ remained nonempty, some $j$ would contain a member of $X$
and some $k$ would miss a member of $Y$. They would be distinct by
\eqref{eq:separation}, contradicting the visit to $(j,k)$. Hence
$W_i=A$. When only the last track remains, parity fixes it as well.
For $m=b-i$ the stage uses $m+2m(m-1)$ operations, including identities.
Summing over $i$ proves the bound.
\end{proof}

\begin{corollary}\label{cor:block}
For even $b\ge2$ there is a connected plane block $\B_b$ of even order
with $b$ distinct port roots in any prescribed boundary order, parity-complete
at all multiplicities. It uses $O(b^4)$ vertices independently of $r$.
\end{corollary}

\begin{proof}
Start the $b$ tracks along the top of a strip. For a listed pair
$i<j$, move the contents of track $i$ to position $j-1$ by adjacent
exchanges. Act on positions $j-1,j$, then undo the routing exchanges
in reverse order. This costs $2(j-i)-1$ copies of
Lemma~\ref{lem:switch}. Each copy occupies its own height in the
strip, even for an identity. All other tracks run straight through.
Between successive switches on a track there is a single edge,
regardless of the number of intervening heights.

At the bottom join consecutive pairs by disjoint arcs. The sets there
agree by Lemma~\ref{lem:schedule}. Each join replaces two dangling ends
by one edge with their common set. Every track meets a switch and the
first pass for $i=1$ uses every adjacent pair. Thus the graph is
connected, its top roots are distinct and all bottom joins have
distinct endpoints. The number of vertices is ten times the number
of switches. Neither the list nor its routing depends on $q$.
\end{proof}
\section{Linear order and bounded pathwidth}\label{sec:chain}

The preceding block would be unnecessarily large if used on the whole
boundary. We pass only the parity information from one block to the next.

\begin{lemma}\label{lem:interface}
Suppose $h\ge r\ge3$, $P\subseteq\Omega$ and $|P|\equiv hq\pmod2$.
Then $P$ is the symmetric difference of $h$ sets of size $q$ in $\Omega$.
\end{lemma}
\begin{proof}
Give each name $x$ an initial count $c_x=\mathbf{1}_{x\in P}$.
Increase counts by twos, never exceeding $h$, until their sum is $hq$.
This is possible since the initial sum is at most $rq\le hq$ and
the sum of the largest allowed counts is at least $rq(h-1)\ge hq$.
The initial and target sums have the same parity.

Write the positions $1,\ldots,h$ cyclically $q$ times. In any order of
the names, give $x$ the next $c_x$ consecutive positions, continuing
where the preceding name stopped. No name receives a position twice.
Each position receives $q$ names, with the required parities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, construction and bounds]
For $t=0$ take two vertices joined by $r$ parallel edges and partition
$\Omega$ among them. Otherwise $t\ge2$. List the ports in the prescribed
order, set $h_0=0$ and let $h_i$ be the integer in $\{r,r+1\}$ congruent
to $i$ modulo two for $1\le i\le t$. Use a chain of $t$ blocks,
the $i$th being
\[
   \B_{b_i},\qquad b_i=h_{i-1}+1+h_i .
\]
Each $b_i$ is even and at most $2r+2$. Arrange $h_{i-1}$ ports on
the left, one at the top and $h_i$ on the right. Join consecutive
blocks by matching the facing ports from top to bottom. This reverses
the two boundary orders and introduces no crossing.

If $\epsilon=0$, terminate the chain with a copy of $\B_{h_t}$, since
$h_t$ is even. If $\epsilon=1$, then $h_t=r$, and we join all $r$
ends to a single new vertex in a fan. The chain is connected and
loopless, has order parity $\epsilon$ and leaves exactly the top
ports exposed, at distinct roots in the prescribed order.

For an admissible word put $P_0=\varnothing$ and
$P_i=B_1\xor\cdots\xor B_i$. Since $|P_i|\equiv iq\equiv h_iq\pmod2$,
Lemma~\ref{lem:interface} supplies labels on the $h_i$ edges to the
right of block $i$ with symmetric difference $P_i$. The entire word
on block $i$ has symmetric difference
\[
                 P_{i-1}\xor B_i\xor P_i=\varnothing.
\]
It extends by Corollary~\ref{cor:block}. At the terminal block we
have $P_t=\varnothing$ in the even case. In the odd case $P_t=\Omega$,
so each name occurs at least once among the $r$ sets. Their total
size is $rq$, and they therefore partition $\Omega$ at the last
vertex. This proves sufficiency without changing any interface label.

There are at most $t+1$ blocks, each of order $O(r^4)$. For pathwidth,
process the blocks from left to right and the switches within each
block in strip order. Make a bag containing the current switch and
all earlier vertices still incident with an edge to the current or a
later switch. Treat a terminal vertex as a one-vertex switch.
Every edge has both ends in a bag and the bags containing a given
vertex are consecutive. Within a block at most $b_i$ earlier endpoints
are waiting along tracks, including endpoints waiting for a bottom
join. Each track has at most one such endpoint. At most $2(r+1)$
more wait on the two interfaces of the current block. Thus a bag has
at most $10+(2r+2)+2(r+1)$ vertices. The same estimate covers an
even terminal block.
\end{proof}

\subsection*{Simplicity and the degree threshold}

Let $F$ be a simple connected $r$-regular graph whose edges split into
$r$ perfect matchings. Delete an edge $ab$, leaving ports at $a,b$.
Any common $q$-set at the ports extends. Assign it to the factor that
contained $ab$ and split the remaining names among the other factors
in sets of size $q$. The deleted edge lies on a cycle formed by two
factors, so the block remains connected. If $F$ is plane, the deletion
puts the two ports on a common face.

Use a fresh such block on each internal edge $uv$, joining $u$ to $a$
and $v$ to $b$ with the set previously carried by $uv$. Even parallel
edges have disjoint new blocks. The result is simple, has the old order
parity and retains the original ports. Plane blocks fit in narrow
neighbourhoods of their edges. In a path decomposition, duplicate
a bag containing $u,v$ once for each edge assigned to it, adding the
vertices of just one replacement block to each duplicate. This increases
the width by at most $|V(F)|$.

For unrestricted embeddings take $K_{r,r}$ with the factors given by
the $r$ cyclic shifts between the two parts. For plane embeddings the
following three choices have bounded order.
\begin{itemize}
\item For $r=3$, take the three perfect matchings of $K_4$.
\item For $r=4$, take the octahedron $K_{2,2,2}$ with parts indexed
by $a,b,c$ and subscripts $0,1$. For each $i,j\in\{0,1\}$, put
$k=i+j\bmod 2$ and take the matching
$\{a_i b_j,a_{1-i}c_k,b_{1-j}c_{1-k}\}$. Each edge between any two
parts occurs exactly once.
\item For $r=5$, use the icosahedron with rims $(a_i)$ and $(b_i)$,
indices modulo five, poles $N,S$ joined to their respective rims,
and belt edges $a_i b_i,a_i b_{i-1}$. Rotate the matching
\[
  \{Na_0,Sb_3,a_1a_2,b_0b_1,a_3b_2,a_4b_4\}
\]
through the five positions. It meets each edge orbit exactly once.
\end{itemize}
The order bounds follow since the original graph has at most $r|V|/2$
internal edges.

Finally suppose the interior is simple and plane, with $n\ge3$ vertices,
$m$ edges and a common port face of boundary length $\ell$, counted
with repetitions. We have $\ell\ge t$. All other faces have length
at least three, so Euler's formula gives
\[
                rn-t=2m\le6n-6-2\ell .
\]
For $r\ge6$ this implies $t\ge6+2\ell\ge6+2t$, a contradiction.
With at most two vertices and at most one port per vertex the degree
is at most two. This completes the proof of Theorem~\ref{thm:main}.

\section{How many multiplicities must be tested?}\label{sec:test}

The construction works directly with sets of size $q$. For a
given multipole we can instead use the additive structure of
the boundary words. The resulting bound depends on the boundary size
and the degree alone.

\begin{theorem}\label{thm:test}
Let $H$ be any $r$-regular multipole of order parity $\epsilon$ with
$t\ge2$ ports and parameters satisfying \eqref{eq:admissible}. If it
is parity-complete for all positive integers $q$ up to
\[
                  Q=2^{t-1}(t+1)(tr)^t ,
\]
then it is parity-complete at every multiplicity.
\end{theorem}

\begin{proof}
The pattern of a name is the set $S\subseteq\{1,\ldots,t\}$ of
positions at which it occurs. There are $N=2^{t-1}$ patterns of
parity $\epsilon$, including the empty pattern when $\epsilon=0$.
Let $n_S$ count the names of pattern $S$. The constraints are
\[
         \sum_S n_S=rq,\qquad \sum_{S\ni i}n_S=q\quad(1\le i\le t).
\]
Eliminating $q$ gives the cone
\[
 K=\{n\in\mathbb R_{\ge0}^{N}:Mn=0\},
 \qquad M_{iS}=r\mathbf{1}_{i\in S}-1.
\]
For any nonzero integral point of $K$, the equation for any one
position shows that $q=(\sum_S n_S)/r$ is a positive integer.
Call $q$ its degree. The integral points form a monoid under addition.
A nonzero integral point is an \emph{atom} if it
is not a sum of two nonzero integral points of $K$. Induction on the
degree decomposes every such point into atoms.

We bound their sizes. On the support of an extreme ray the restricted
matrix has nullity one. Otherwise a small perturbation in both directions
along an independent kernel vector would split the ray. Hence the support
size $k$ is at most $t+1$. Take $k-1$ independent rows on the support.
Their signed maximal minors give a generator after choosing the sign,
and division by the common divisor gives a primitive integral generator.
Each coordinate is at most $(k-1)!\,r^{k-1}\le(tr)^t$ by determinant
expansion.

Intersecting $K$ with $\sum_S n_S=1$ gives a compact polytope.
Decompose a point of this section into vertices and discard affine
dependencies until at most $N$ vertices remain. Thus any atom is a
nonnegative linear combination of at most $N$ primitive ray generators.
If a coefficient is at least one, we may subtract the corresponding
generator and stay in the integral cone, so the atom must equal that
generator. Otherwise all coefficients are below one. In either case
the sum of the coordinates is at most $N(t+1)(tr)^t$, which also bounds
the degree.

Finally, decompose the pattern counts of the prescribed word into
atoms. For each pattern distribute its actual names to the summands
in the indicated numbers. An atom of degree $q_j$ receives $rq_j$
distinct names and exactly $q_j$ of them at each port. The hypothesis
gives a colouring on $H$ for each of these disjoint palettes. Taking
their union on each edge recovers the original named word at the
original multiplicity.
\end{proof}

For $t=0$ it suffices to test $q=1$ by using disjoint palettes.
For four ports and even order the grouping in Lemma~\ref{lem:switch}
also reduces the test to $q=1$ on any given multipole.
Already at six ports such grouping can fail. For $r=3$, $q=2$ take
the names to be the six edges of two disjoint triangles on the six
port positions. Each position receives its two incident names.
A onefold group would be a perfect matching of the two triangles.

\begin{proposition}\label{prop:atoms}
At each fixed $r\ge3$ and every $q\ge1$, an even pattern monoid
with $t=2rq$ has an atom of degree $q$.
\end{proposition}
\begin{proof}
Take a $q$-set $A\subset\Omega$, $a\in A$ and $b\notin A$. The $2rq$
port labels consist of two copies of each of the sets
\[
 A,\qquad (A\setminus\{a\})\cup\{y\}\quad(y\notin A),\qquad
 (A\setminus\{x\})\cup\{b\}\quad(x\in A\setminus\{a\}).
\]
A summand would select a subset of the names meeting each displayed
set in the same number of elements. Comparison with $A$ forces every
$y\notin A$ to have the same selection indicator as $a$, then every
$x\in A\setminus\{a\}$ to have the same indicator as $b$. The selected
subset is empty or all of $\Omega$.
\end{proof}

These atoms obstruct splitting the palette into groups of uniformly
bounded degree as $t$ grows. They give no lower bound on the first
multiplicity at which a particular multipole might fail the test.

\section{Completion and replacement}\label{sec:cuts}

An \emph{$r$-graph} is a loopless $r$-regular multigraph in which every
odd set of vertices has at least $r$ edges to its complement. Let $H$
be an $r$-regular multipole. We now allow several ports at the same
root. For $S\subseteq V(H)$ let $d_H(S)$ count the internal edges
leaving $S$ and the ports rooted in $S$, with multiplicities.
A completion attaches a disjoint multipole along the numbered ports,
retaining all internal edges of $H$ and turning each port into one
edge. Connectivity of the completed graph is not required.

\begin{theorem}\label{thm:closure}
For $r\ge3$ the following conditions are equivalent.
\begin{enumerate}
\item $d_H(S)\ge r$ whenever $|S|$ is odd.
\item $H$ has a $q$-fold colouring for some positive integer $q$.
\item $H$ has a completion to an $r$-graph.
\end{enumerate}
When they hold, the multipole of Theorem~\ref{thm:main} gives such
a completion. If $H$ is drawn in a disc with its free ends on the
boundary, this completion can be plane.
\end{theorem}

\begin{proof}
Each matching row meets the boundary of an odd set at least once,
so (2) implies $q d_H(S)\ge rq$ for every odd $S$. Also (3) implies
(1) by taking the same set of vertices in the completed graph.

Suppose (1) holds. Attach a private leaf to each port to form a graph
$K$ and give each edge weight $1/r$. The weighted degrees are one at
the old vertices and $1/r$ at the leaves. We check the odd-set
inequalities of Edmonds' matching polytope theorem \cite{Edmonds}.
Take an odd set consisting of old vertices $S$ and $\ell$ leaves, of
which $u$ have their roots in $S$. Since
$2|E_H(S)|=r|S|-d_H(S)$, the required inequality is
\begin{equation}\label{eq:odd}
 \frac{2}{r}\bigl(|E_H(S)|+u\bigr)\le |S|+\ell-1
 \quad\Longleftrightarrow\quad d_H(S)\ge r+2u-r\ell .
\end{equation}
For odd $|S|$ this follows from (1) and $u\le\ell$. For even $|S|$,
$\ell$ is positive and odd. If $u=0$ the right-hand side of the cut
bound is nonpositive. If $u>0$ it is at most two, while $d_H(S)$
is a positive even integer because $S$ contains a port root.
This proves \eqref{eq:odd} in all cases.

The weight vector is therefore a convex combination of incidence
vectors of matchings. Choose a representation with affinely independent
support. Its coefficients are rational by linear algebra. Every
positive-weight matching covers every old vertex, since the weighted
degree there is one. Choose $q$ so that multiplying the coefficients
by $rq$ makes them integral. The resulting $rq$ matching rows use each
edge exactly $q$ times. Restoring the leaf edges to ports gives (2).

Now the word of any colouring in (2) satisfies \eqref{eq:parity} and its
parameters satisfy \eqref{eq:admissible}. Extend the word on $\U$ with
the same names at the same $q$ and glue. Every row is a perfect matching
of the completed graph, so the same odd-set count proves (3).
For a plane completion use the prescribed order with the two disc
boundaries oppositely oriented.
\end{proof}

The rational decomposition proves existence at some multiplicity
and hence at its multiples. It gives no prescribed value such as
$q=2$. By contrast, if a colouring is supplied, its multiplicity and
every one of its rows on the retained side can be kept.

\begin{corollary}\label{cor:replace}
Replace one shore of a cut of an $r$-graph by $\U$ of the same order
parity, joining the ports to the original outside endpoints.
The result is an $r$-graph. Every $q$-fold colouring of the original
graph extends from its retained shore to the replacement with exactly
the same sets on the retained edges and on each cut edge.
\end{corollary}
\begin{proof}
The retained shore satisfies (1) of Theorem~\ref{thm:closure}.
The two shores have the same order parity since an $r$-graph has even
order. Apply the theorem and, for any given colouring, use the last
gluing step with its prescribed word.
\end{proof}

\paragraph{Plane pieces with prescribed rows.}
A factorisation of a planar $d$-graph into $d$ perfect matchings gives
a onefold colouring of either shore by restriction. For $3\le d\le8$
the planar factorisation results are described in
\cite[Theorem 1.2 and the preceding discussion]{CES}. For all $d$
the factorisation is stated in the preprint of Jiang, Ma and Shi
\cite{JMS}. The following application in higher degrees uses that
external result. Theorems~\ref{thm:main} and~\ref{thm:closure} do not.

Take $q$ copies of each edge and port of a plane multipole in a disc.
Prescribe $p$ matching rows covering the vertices, without exceeding any
available multiplicity. Delete the copies they use. The remaining
multipole has degree $d=rq-p$. The prescribed rows can be completed
on this piece if and only if every odd set has residual boundary
size at least $d$. Necessity follows by counting. For sufficiency at
$d\ge3$ apply Theorem~\ref{thm:closure} to the residual multipole,
factor the plane completion and restrict its $d$ matchings. The
parallel copies can be drawn side by side and their surviving port
ends remain on the boundary. For $d=2$ alternate colours on paths
and even cycles, since the cut condition excludes odd cycle components.
Degrees zero and one are immediate. The new rows need not fit any
particular colouring on the other shore.

\subsection*{Why a plane switch cannot force a crossing}

The freedom to exchange two inputs in Lemma~\ref{lem:switch} does
not allow one to require that two pairs of opposite labels agree.

\begin{proposition}\label{prop:cross}
Suppose a plane $r$-regular multipole with four ports in cyclic order
has a $q$-fold colouring with word $(A,B,A,B)$, where $r\ge2$.
At that same $q$ it also has a colouring in which both pairs of
opposite ports have unequal labels.
\end{proposition}
\begin{proof}
If $A\ne B$, choose $x\in A\setminus B$ and $y\in B\setminus A$.
If $A=B$, choose $x\in A$ and $y\in\Omega\setminus A$.
Each port contains exactly one of $x,y$. Superimpose the two matching
rows, drawing two copies of any common edge. All internal vertices
have degree two. The four ends therefore belong to two disjoint
alternating paths. In a disc their ends cannot interlace, so each
path joins neighbouring ports. Interchange $x$ and $y$ along one
path. Both rows still cover every vertex and every edge retains its
multiplicity. Precisely two neighbouring port sets change, while
their opposite sets stay fixed.
\end{proof}

In particular, the switch permits a crossing assignment but cannot
enforce it. Likewise Corollary~\ref{cor:replace} only transfers
colourings to the replacement. Extending back would require the
removed shore to realise the same named word. Thus this
replacement alone does not prove the Berge--Fulkerson conjecture.

\newpage
\section*{Computational checks}

Run \texttt{python anc/verify\_caps.py} with Python 3.10 or later.
The script uses only the standard library. It checks the switch on
all admissible words for the five pairs $(r,q)$ given by
$(3,1)$, $(3,2)$, $(4,2)$, $(5,1)$ and $(6,1)$, a total of
$9\,243$ words. It also checks the three simple planar factorisations.
For Lemma~\ref{lem:schedule} it tests all even words for
$(r,q,b)$ equal to $(3,1,6)$, $(3,2,4)$, $(4,2,4)$ or $(4,1,6)$,
followed by 100 reproducible random tests.

For each line below the script builds the entire multipole twice,
using the indicated multiplicities. It checks connectivity and every vertex
partition in both instances and compares their ordered lists of
edge endpoints and port roots. The six-port test at $q=2$ uses
the two triangles from Section~\ref{sec:test}.
\begin{center}
\begin{tabular}{@{}cccrr@{}}
\toprule
$r$ & $(t,\epsilon)$ & Values of $q$ & Vertices & Internal edges\\
\midrule
3 & $(0,0)$ & $1,3$ & $2$ & $3$\\
3 & $(6,0)$ & $1,2$ & $59\,760$ & $89\,637$\\
3 & $(3,1)$ & $1,3$ & $24\,001$ & $36\,000$\\
4 & $(4,1)$ & $1,2$ & $96\,401$ & $192\,800$\\
\bottomrule
\end{tabular}
\end{center}
These counts refer to the construction before the optional
edge replacements for simplicity. The proofs above do not depend
on the computations.

\paragraph{AI assistance.}
AI tools assisted with the proofs, the exposition and the verification code.

\end{document}